\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=28mm,top=27mm,bottom=28mm,headheight=15pt,headsep=9mm,footskip=13mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{microtype}
\usepackage{xcolor,fancyhdr}

\definecolor{petrol}{HTML}{00595C}
\definecolor{stem}{HTML}{29404D}
\definecolor{steel}{HTML}{49636E}

\usepackage[colorlinks=true,linkcolor=petrol,urlcolor=petrol,citecolor=petrol,
    bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}

\def\papername{Phase-only and magnitude-only measurements have the same uniform recovery masks}
\def\runningname{Phase-only and magnitude-only measurements}

\hypersetup{
  pdftitle={\papername},
  pdfauthor={Kevin Cui},
  pdfsubject={Phase retrieval and phase-only signal reconstruction}
}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\headtag}[1]{\textsf{\small\color{steel}#1}}

\newtheoremstyle{mainstat}{9pt plus 2pt}{6pt plus 2pt}{\itshape}{}%
  {\bfseries\color{petrol}}{.}{.55em}{}
\theoremstyle{mainstat}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}

\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\headtag{\thepage}}}

\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{first}

\noindent{\LARGE\bfseries\color{stem}\raggedright
Phase-only and magnitude-only measurements\\[2pt]
have the same uniform recovery masks\par}
\vspace{3.5mm}
\noindent{\large\color{stem}Kevin Cui}\hfill\headtag{28 December 2026}\par
\vspace{2mm}{\color{petrol}\hrule height 1.1pt}\vspace{4.5mm}

\noindent{\small\color{stem}\textbf{Abstract.}\enspace
For every finite collection of complex affine measurements, observing
the phase of each output with a distinct zero symbol is injective on
all signals exactly when observing the magnitudes is injective. The
homogeneous version holds with the respective scale ambiguities.
The proof transfers arbitrary erasure patterns, worst-case Hamming
distances, and global calibration perturbation margins identically
between the two readouts. Consequently, the sharp fixed affine phase
measurement count is $3d$, closing the $2d+1$ to $3d$ gap in the
phase-only literature, and in homogeneous dimension $d=2^j+1$ the sharp
phase count is $4d-4$. In contrast, adaptive feedback separates the two
devices by one query: $2d$ phases versus $2d+1$ magnitudes in the affine
case, and $2d-1$ versus $2d$ in the homogeneous case. With sequential
feedback, exactly $2E+S$ additional queries are necessary and sufficient
for $E$ substitutions and $S$ erasures in all four models. We also
construct a single polynomial array attaining the full affine bound
$3d+2E+S$ with linear-system decoders, a bounded Chebyshev version with
dimension-independent inverse estimates on a prescribed ball, an exact
three-way formula for the Frobenius calibration margin showing that a
positive global margin costs $m_{\mathrm{PR}}(d+1)-1+k$ rows (exactly
$4d-1+k$ when $d$ is a power of two), and a finite-field quadratic
extension analogue isolating the exact Hamming-distance effect of zero
symbols. Core equivalence, counting, polynomial uniqueness, and
quadratic-extension identities are formally verified in Lean~4.\par}
\vspace{4.5mm}

\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Task in $\C^d$ & Fixed & Two or more batches\\
\midrule
Affine phase & $3d$ & $2d$\\
Affine magnitude & $3d$ & $2d+1$\\
Homogeneous phase, $d\ge 2$ & $m_{\mathrm{PR}}(d)$ & $2d-1$\\
Homogeneous magnitude, $d\ge 2$ & $m_{\mathrm{PR}}(d)$ & $2d$\\
\bottomrule
\end{tabular}
\end{center}
\noindent{\small Here $m_{\mathrm{PR}}(d)$ denotes the classical minimum
number of rank-one intensity measurements required for uniform complex
phase retrieval on $\C^d$. The table does not assign $m_{\mathrm{PR}}(d)$
a single closed formula for general $d$.\par}

\section{Two measurements of the same complex number}
Let $a_1,\ldots,a_m$ be complex-linear functionals on $\C^d$ and put
$f_j(x)=a_j x+b_j$. Define
\[
  \operatorname{ph}(z)=
    \begin{cases}z/|z|&z\ne 0,\\0&z=0,\end{cases}
  \qquad
  P_f(x)=(\operatorname{ph}(f_j(x)))_j,\quad M_f(x)=(|f_j(x)|)_j .
\]
The measurement family is finite. It is held fixed unless we explicitly
allow feedback. In the affine problem the goal is to recover \emph{every}
$x\in\C^d$ exactly. In the homogeneous problem $b=0$, the phase data
should determine $x$ up to a positive real scalar, and the magnitudes up
to a complex scalar of modulus one. In both problems the zero signal is
included. A mask is any subset of the row indices retained in both
devices.

\begin{theorem}[Uniform equivalence under all masks]\label{ph:eq}
For every finite family and every mask the following two equivalences hold.
\begin{enumerate}
\item On the affine problem the phase map is injective if and only
if the magnitude map is injective.
\item On the homogeneous problem the phase map is injective modulo
positive scaling if and only if the magnitude map is injective
modulo the unit circle.
\end{enumerate}
\end{theorem}

\subsection{The two-dimensional calculation}
Write $[z,w]=\operatorname{Im}(\overline{z}w)$. We use
\begin{equation}\label{ph:rot}
  |z+iw|^2-|z-iw|^2=-4[z,w].
\end{equation}
For finite lists $(z_j),(w_j)$ satisfying $[z_j,w_j]=0$ simultaneously,
there exists a real $t$ such that
\begin{equation}\label{ph:line}
  \operatorname{ph}(z_j+t w_j)=
  \operatorname{ph}(z_j+(t+1)w_j)\qquad\text{for every }j.
\end{equation}
Indeed if $w_j\ne 0$, write $z_j=r_j w_j$ with $r_j\in\R$, and take $t$
strictly larger than every $-r_j$ in this finite list. A zero $w_j$
imposes no requirement. In particular a zero measurement at the
original center causes no gap in the proof.

\begin{proof}[Proof of Theorem~\ref{ph:eq}]
It suffices to keep an arbitrary set of rows throughout. In the affine
case both properties are equivalent to the rank condition
\begin{equation}\label{ph:rank}
 \text{For every }x\in\C^d,\qquad
        [f_j(x),a_j u]=0\ \text{for all }j\quad\Longrightarrow\quad u=0.
\end{equation}
If the condition fails, \eqref{ph:rot} gives equal magnitudes for
$x+iu$ and $x-iu$, and \eqref{ph:line} gives equal phases for
$x+tu$ and $x+(t+1)u$. Conversely equal phases at distinct $x,y$
give \eqref{ph:rank}'s left-hand side with $u=y-x$.
For a magnitude collision at $p,q$ take
$x=(p+q)/2$, $u=i(p-q)$. Then
\[
  [f_j(x),a_j u]=\tfrac{1}{2}(|f_j(p)|^2-|f_j(q)|^2)=0.
\]

In the homogeneous case we may assume the linear map has zero kernel,
since otherwise neither property holds. If two inputs with equal phase
data are not positively proportional, they must be complex-linearly
independent, since at a nonzero measurement a complex multiplier
preserving phase is positive. For such a pair $x,u$, \eqref{ph:rot}
gives equal magnitudes at $x\pm iu$, which are still independent. In
the other direction two inputs $p,q$ with the same magnitudes but not
related by a unit scalar must also be independent. Then
$(p+q)/2$ and $i(p-q)$ are independent and \eqref{ph:line} gives
independent inputs with equal phases. This proves both equivalences.
\end{proof}

The proof is uniform over signals. It need not match the separate
fibers at any specified input. For example $f_1(z)=z$, $f_2(z)=z-1$
distinguish a nonreal point from all others by its two phases, while
its complex conjugate has the same two magnitudes. Nor does the result
apply to arbitrary infinite families. The countable family $z-t$,
$t\in\Q$, separates the whole complex plane by phases:
two points on the real line have a rational point between them,
and otherwise one can choose a rational point off their joining line.
Magnitudes still leave conjugation invisible.

\subsection{What is preserved under errors}
For each measurement type define the minimum Hamming distance over
inequivalent inputs in its own problem. A distance of at least $k+1$
means that every deletion of at most $k$ coordinates leaves uniform
recovery possible. Theorem~\ref{ph:eq} thus gives identical minimum
distances and, more strongly, identical correctable erasure patterns.
The usual disjoint-ball argument gives the same capability against
$E$ arbitrary corruptions and $S$ identified erasures, with criterion
$d_{\min}\ge 2E+S+1$. The statement also holds for zero distance.
It does not say that distances of corresponding individual pairs agree.

\section{Measurement counts}
\begin{theorem}[Affine count]\label{ph:count}
For all $d\ge 1$ the least number of fixed complex affine phase
measurements for all signals is exactly $3d$.
\end{theorem}
\begin{proof}
Theorem~\ref{ph:eq} transfers the affine magnitude theorem of Gao, Sun,
Wang, and Xu \cite[Theorem~3.2]{Gao}. Here is an independent argument in
phase notation. Full recovery implies that the linear parts span
the complex dual. Find an $x\in\C^d$ making $d$ independent affine rows
zero. At that center the remaining $m-d$ equations in \eqref{ph:rank}
are real linear equations in $2d$ real unknowns, so necessarily
$m-d\ge 2d$. For sufficiency, for every coordinate use
$z,z+1,z+i$. Subtracting the first area equation from each of the
others forces the imaginary and real parts of the variation to vanish.
\end{proof}

Chen and Ng's arXiv version \cite[Section~7.2, Theorems~11--12]{CN}
establishes the interval $2d+1\le m'_{\mathrm{all}}(d)\le 3d$ and gives
the attaining construction. Theorem~\ref{ph:count} closes that interval
for the stated finite affine model; its dimension count parallels the
magnitude proof of \cite{Gao}.

For the homogeneous problem let $m_{\mathrm{ph}}(d)$ count fixed phase
measurements for uniform recovery up to positive scale. It equals
the classical complex rank-one phase retrieval minimum $m_{\mathrm{PR}}(d)$
by Theorem~\ref{ph:eq}. In particular for $d\ge 2$ the generic upper
bound is $4d-4$ by Conca, Edidin, Hering, and Vinzant
\cite[Theorem~1.1]{CEHV}. For $d=2^j+1$, $j\ge 0$, equality holds by
their Proposition~5.4 (the $d=2$ case also follows by elementary
linear algebra). For $d>4$ the lower bound
\[
  4d-2-2\,\operatorname{popcount}(d-1)
  \ \le\ m_{\mathrm{ph}}(d)\ \le\ 4d-4
\]
follows by discarding the nonnegative correction in Wang and Xu
\cite[Theorem~5.2]{WX}; the lower bound for general Hermitian
measurements applies in particular to rank-one ones. We do not
transfer their generalized upper bound. These are bounds on uniform
recovery, distinct from the almost-everywhere threshold.
In the dimensions $2^j+1$ the minimum with $E$ substitutions and
$S$ erasures is exactly $4d-4+2E+S$: a generic family has every
$4d-4$ subfamily injective by the finite intersection of generic
conditions, and fewer rows violate the deletion criterion.

\section{Feedback breaks the equality}\label{ph:adaptive}
All queries below still return one scalar phase or one magnitude.
The choices may depend arbitrarily on the previous answers.
Only deterministic worst-case counts are considered.

\begin{theorem}[Two batches suffice]\label{ph:feedback}
For $d\ge 1$ the adaptive affine counts are $2d$ phases and $2d+1$
magnitudes. For $d\ge 2$ the adaptive homogeneous counts are $2d-1$
phases and $2d$ magnitudes. Each upper bound uses at most two batches
and each lower bound allows unrestricted feedback. For the homogeneous
case $d=1$ a single measurement of either kind suffices.
\end{theorem}

\begin{proof}[Affine phase data]
Maintain a relatively open nonempty set in a real affine subspace
of consistent inputs. If the next form vanishes identically there,
answer zero. Otherwise choose a point with nonzero value. Fixing its
phase imposes one real linear equality and one strict inequality,
so the dimension loss is at most one. Thus $2d$ queries are necessary.
For each nonzero coordinate $z$ first learn $u=\operatorname{ph}(z)$,
then read $\operatorname{ph}(z+iu)$. The argument of $|z|+i$
determines $|z|$. Zero coordinates need no second probe.
\end{proof}

\begin{proof}[Affine magnitude data]
Use squared magnitudes, which contain exactly the same information.
Through the first $2d-1$ replies maintain a nonempty connected smooth
embedded submanifold of $\C^d$ without boundary that is closed as a
subset of $\C^d$, of real dimension at least $2d$ minus the number of
queries. Initially take $\C^d$. For a constant restriction keep the
manifold. Otherwise the image is a nondegenerate interval by
connectedness, so by Sard's theorem \cite{Sard} there exists an
attained regular value in the interior of its range. A connected
component of the level set is again a nonempty connected smooth embedded
submanifold without boundary, closed in $\C^d$, and has dimension one
less. The next measurement is fixed once the branch is fixed; no
regularity of the strategy is needed.

If the previous linear parts do not span $(\C^d)^*$, the full consistent
set contains an entire complex affine line through a consistent input,
and one remaining magnitude cannot separate that line. If they span,
the maintained manifold $M$ is bounded because the fixed magnitudes
bound all independent linear coordinates, hence compact since $M$ is
closed in $\C^d$. Moreover $\dim_{\R} M\ge 1$. No continuous real
function $h\colon M\to\R$ is injective: otherwise compactness and
connectedness would make $h$ a homeomorphism onto a nondegenerate
closed interval $[u,v]$. If $\dim_{\R} M=1$, let $p=h^{-1}(u)$ and pick
an open coordinate interval $U\ni p$ in $M$; then $h(U)$ contains
$[u,u+\varepsilon)$ for some $\varepsilon>0$, so
$V=h^{-1}([u,u+\varepsilon))$ is a connected open neighborhood of $p$
in $U$ (hence an open interval) whose deletion $V\setminus\{p\}$ is
disconnected, whereas $(u,u+\varepsilon)$ is connected. If
$\dim_{\R} M\ge 2$, choose $q\in M$ with $h(q)\in(u,v)$ and a small
open coordinate ball $B\ni q$ mapped into $(u,v)$; then $B\setminus\{q\}$
is connected whereas $h(B)\setminus\{h(q)\}$ is disconnected. This
proves the lower bound.

For the upper bound read $|z|$ and $|z+1|$ in each coordinate.
There are only finitely many inputs left. One further affine magnitude
separates them: each distinct pair excludes a proper real polynomial
zero set in the row parameters, and a finite union cannot fill the
parameter space.
\end{proof}

\begin{proof}[Homogeneous measurements]
Ignore initial zero functionals. At the first nonzero functional
restrict to the affine chart where its value equals one. Its reply is
fixed, and no two distinct points of the chart are equivalent under
either ambiguity. The remaining problem is affine in $d-1$ complex
variables. This gives both lower bounds for $d\ge 2$.

For phases measure all coordinate phases, choose a nonzero pivot
$p$, and for every other nonzero coordinate $z$ measure
$\operatorname{ph}(z+i\operatorname{ph}(z)p/\operatorname{ph}(p))$.
This gives $|z|/|p|$ and uses at most $d-1$ additional measurements.
An all-zero reply identifies zero.

For magnitudes put $f(z)=\sum_{j=0}^{d-1}x_j z^j$. Take $2d-1$
measurements at distinct points of the unit circle. The Laurent
polynomial $f(z)\overline{f(1/\overline{z})}$ is determined by these
values after squaring and interpolating; this is the standard
one-dimensional autocorrelation step \cite{Fourier}. If nonzero,
multiplication by $z^{d-1}$ gives a known ordinary polynomial of which
$f$ is a divisor. There are only finitely many monic divisors and
the modulus of the leading coefficient is fixed for each valid
choice. Thus there are finitely many remaining unit-circle orbits.
One more linear magnitude separates these orbits: two inequivalent
vectors have different rank-one Hermitian matrices and hence do not
give identical magnitude functions on the row parameter space.
The zero polynomial is immediate.
\end{proof}

\section{Quantitative recovery and its limits}
The mask theorem concerns exact information. For a separate stability
statement suppose first that an affine system is uniformly injective.
For a compact signal set $K\subset\C^d$ define
\[
 \kappa_K=\min_{x\in K,\ \|v\|_2=1}\sum_j |[f_j(x),a_j v]|,\qquad
 R_K=\max_{x\in K}\|f(x)\|_2 .
\]
For nonempty $K$ and $d\ge 1$, \eqref{ph:rank} and compactness give
$\kappa_K>0$. For $x,y\in K$,
\[
 \kappa_K\|x-y\|_2
    \le\sum_j |[f_j(x),f_j(y)]|
    \le R_K^2\|P_f(x)-P_f(y)\|_\infty .
\]
The last bound uses $|\sin\theta|\le|1-e^{i\theta}|$ and
Cauchy--Schwarz, with zero products handled directly.
There is also a constrained least-squares decoder. For reported phases
$p$ with $\|p-P_f(x)\|_\infty\le\varepsilon$ minimize
$\|([p_j,f_j(y)])_j\|_2$ over $y\in K$. Its minimum is at most
$R_K\varepsilon$ by testing $x$. Replacing $p$ by the true phase vector
adds at most another $R_K\varepsilon$. By Cauchy--Schwarz the error
in the recovered input is at most $2R_K^2\varepsilon/\kappa_K$.
This optimization is convex when $K$ is convex.

For a uniformly recovering homogeneous system let $U=\operatorname{im}A$
and normalize nonzero outputs to length one. On this unit sphere put
\[
 c=\min_{\substack{z,w\in U,\ \|z\|=\|w\|=1\\
                   \operatorname{Re}(z^*w)=0}}\ \sum_j |[z_j,w_j]|.
\]
Then $0<c\le 1$. A zero sum would imply complex proportionality by
the homogeneous proof of Theorem~\ref{ph:eq}, and the zero areas
would make that multiplier real, contradicting real orthogonality.
For unit $z,w$ write $a=\operatorname{Re}(z^*w)$. When $a\ge 0$,
subtract $az$ from $w$ to get
$c\sqrt{1-a^2}\le\sum_j|[z_j,w_j]|$, and
$\sqrt{1-a^2}\ge\|z-w\|_2/\sqrt{2}$. When $a<0$ some nonzero product
has negative real part, so the corresponding phase distance exceeds
$\sqrt{2}$. Consequently in measurement coordinates
\[
 \|\operatorname{ph}(z)-\operatorname{ph}(w)\|_\infty
             \ \ge\ c\,\|z-w\|_2/\sqrt{2} .
\]
This is a bound on the inverse. The forward phase of a scalar is
discontinuous at zero. No equality of noise distributions or
numerical conditioning of the two devices is assumed.

\section{One array attaining the entire affine error bound}\label{ph:sample}
The equality of successful masks for a given array does not by itself
produce good masks. A construction consisting of three readings on
each coordinate loses that coordinate's guarantee if one of its three
readings is lost. The following design can be extended one row at a
time, with no change to earlier measurements.

\begin{theorem}[An arbitrary set of distinct real nodes]\label{ph:array}
Write a signal in $\C^d$ as a real pair of polynomials $X,Y$ of degrees
less than $d$ by using the same real basis on both parts. Take fixed
real polynomials $A,B$ of degrees $d,2d$ respectively. At any distinct
real nodes $t_j$ measure
\[
  F(t_j)=(A+X)(t_j)+i(B+Y)(t_j).
\]
Choose one of the following three readouts for the whole array.
\begin{enumerate}
\item Its complex phase, with zero recorded separately.
\item Its magnitude.
\item Its unoriented real line in the complex plane, with a separate
zero symbol.
\end{enumerate}
For every $m\ge 3d$, every $3d$ of the $m$ rows suffice for recovery,
and the minimum Hamming distance is $m-3d+1$ in each problem.
The optimal fixed count with $E$ arbitrary substitutions and $S$
identified erasures is $3d+2E+S$ in all three models.
\end{theorem}
\begin{proof}
Use the same real basis on both polynomial components so that
evaluation really is a complex-linear measurement before adding
the fixed background. Write $R=A+X$, $I=B+Y$ and let $U,V$,
both of degrees less than $d$, be the differences of another input
from this one. At an agreement of directions, even at zero,
\[
  RV-IU=0.
\]
The polynomial has degree at most $3d-1$. At $3d$ distinct nodes
it must vanish identically. If $U\ne 0$, $IU$ has degree at least
$2d$, while $RV$ has degree at most $2d-1$. Thus $U=0$, and $V=0$
follows from $R\ne 0$.

An agreement of magnitudes is a root of
$2RU+U^2+2IV+V^2$, again of degree at most $3d-1$.
The high degrees first force $V=0$, and then $U(2R+U)=0$
forces $U=0$. Equivalently one can apply Theorem~\ref{ph:eq}.
The lower bound for every fixed family under the first two readouts
is Theorem~\ref{ph:count} and the mask equivalence. The line symbol
is a function of phase and cannot require fewer measurements.
Deleting $m-3d+1$ entries leaves too few rows under each readout.
This proves the exact distance and the count with errors.
\end{proof}

For $d=1$ the choice $A(t)=t$, $B(t)=t^2$ puts the centers on a
parabola. For $d=2$ take $X=x_0+x_1 t$, $Y=y_0+y_1 t$,
$A=t^2$, and $B=t^4$. Nine nodes suffice to lose one reading and
replace any other reading by an arbitrary symbol. The guarantee
specifies a single readout per experiment; switching devices
independently across rows is a different problem.

\subsection{Recovering the coefficients by linear systems}
The following decoders are for exact arithmetic. Discard the
identified erasures; at least $3d+2E$ nodes remain. The polynomial
error-locator method and rational interpolation in the presence of
errors are established tools \cite{GLZ,GLLZ}. We give the degree
bounds for this particular family, including simultaneous zeros and
a possible common polynomial factor.

\paragraph{Directions.}
Represent a reported line or phase by a real pair $(a_j,b_j)$,
using $(0,0)$ at a zero report. Find any nonzero pair of real
polynomials $P,Q$ of degrees at most $d+E,2d+E$ with
\[
  a_j Q(t_j)-b_j P(t_j)=0.
\]
This is a homogeneous linear system. A solution exists since the
true pair $R,I$ multiplied by the product of $t-t_j$ over the
corrupted locations works. Even when a reported zero gives no
equation, $RQ-IP$ vanishes at every correct location, including
the true zeros. Its degree is at most $3d+E$, and its apparent top
coefficient might not cancel for an arbitrary solution.
Accordingly impose also the linear equation
\[
  \operatorname{lc}(A)[t^{2d+E}]Q
  =\operatorname{lc}(B)[t^{d+E}]P .
\]
It preserves the stated solution and reduces the degree to at most
$3d+E-1$. Thus $RQ-IP$ vanishes identically and $P\ne 0$.
Solve $(A+X)Q=(B+Y)P$ coefficientwise for $X,Y$. The true
coefficients solve it. Any other solution would have the same
rational direction, so the degree argument in Theorem~\ref{ph:array}
proves uniqueness. No division at a sample, coprimality of $R,I$,
or reconstruction of the actual error locator is required.

\paragraph{Magnitudes.}
Subtract the known background $A^2+B^2$ from the squared reports.
The true residual is a polynomial
\[
  H=2AX+2BY+X^2+Y^2
\]
of degree at most $3d-1$. Find a nonzero polynomial pair $L,N$,
of degrees at most $E,3d+E-1$, satisfying
$N(t_j)=L(t_j)H_j$ at all retained nodes, using the observed
residual $H_j$. The same root count gives $N=LH$, $L\ne 0$.
The coefficients of $H$ in degrees $3d-1$ down to $2d$ give $Y$
by a triangular solve. Subtract $2BY+Y^2$.
The remaining expression is $2AX+X^2$. Determine the coefficients
of $X$ from highest to lowest: in degree $d+k$, the only unknown
term at step $k$ is $2\operatorname{lc}(A)[t^k]X$, because in
$X^2$ both indices must exceed $k$. In both decoders the result
may be checked by evaluating the original readout and counting
discrepancies.

\subsection{A bounded design with conditioning independent of dimension}
A power basis on large real nodes can be an impractical choice.
Here is a quantitative version at the minimum sample count. Use
$T_j(\cos\theta)=\cos(j\theta)$, the real basis
$1,\sqrt{2}\,T_1,\ldots,\sqrt{2}\,T_{d-1}$, $A=L T_d$, $B=L T_{2d}$,
and $t_j=\cos((j+1/2)\pi/m)$ for $0\le j<m$, $m\ge 3d$.
Write $\|\cdot\|_m$ for root mean square on those nodes, and
$\|\cdot\|_2$ for Euclidean coefficient norm.

\begin{theorem}[Stable on a prescribed ball]\label{ph:condition}
For $\|x\|_2,\|y\|_2\le R$ and $L>0$ with
$L\ge 8\sqrt{2d-1}\,R$, either observation map
$G=M_f$ or $G=L P_f$ satisfies
\[
  \tfrac{1}{7}\|x-y\|_2
  \ \le\ \|G(x)-G(y)\|_m
  \ \le\ 2\|x-y\|_2 .
\]
The bound on $L$ prices the required reference strength. The norm
is on the full grid. The theorem does not give uniform conditioning
for all subsets of $3d$ nodes or under computational roundoff.
\end{theorem}
\begin{proof}
The listed basis, extended to degree $m-1$, is orthonormal on this
grid by the finite cosine sum. If $U,V$ are coefficient differences
as before, put $D=\|(U,V)\|_2$. The cosine product formula gives
\[
  \|T_d U+T_{2d}V\|_m^2
  =\tfrac{1}{2} D^2+\tfrac{1}{2}\sum_{j=1}^{d-1} u_j v_{d-j}
  \ \ge\ \tfrac{1}{4}D^2 .
\]
Here $u_j,v_j$ are the normalized basis coefficients. The overlap
lies only in degrees $d+1,\ldots,2d-1$. The same bound applies with
$U,V$ replaced by $V,-U$.

The signal at every node has modulus at most
$\rho=\sqrt{2d-1}\,R\le L/8$. The unscaled background
$T_d+iT_{2d}$ has modulus between $\sqrt{7}/4$ and $\sqrt{2}$, since
$T_{2d}=2T_d^2-1$. Thus the two complex outputs $z,w$ at any node
have moduli in $[aL,bL]$ for $a=\sqrt{7}/4-1/8$ and $b=\sqrt{2}+1/8$.
The root mean square of $|w|^2-|z|^2$ is at least
$(L-2\rho)D$, by the cosine bound and the pointwise perturbation
estimate $2\rho|w-z|$. For $[z,w]$ it is at least $(L/2-\rho)D$.
Division by $2bL$ in the first case and by $b^2L^2$ in the second
gives the claimed lower bounds, using
$|[z,w]|\le |z||w||\operatorname{ph}(z)-\operatorname{ph}(w)|$.
The upper bounds follow from the reverse triangle inequality and
\[
  |z-w|^2=(|z|-|w|)^2+|z||w|\,|\operatorname{ph}(z)-\operatorname{ph}(w)|^2
\]
at the nonzero outputs on this ball.
\end{proof}

\section{The exact margin against calibration error}\label{ph:margin}
Suppose the coefficients used by the apparatus can change slightly.
Here the reconstruction uses the \emph{realized} coefficients; the
question is whether the realized apparatus still identifies all signals.
Unknown calibration drift during inversion is a separate issue.

Write $F=[A\ b]$ for the $m$ complex affine rows, and $\widehat{x}=(x,1)$.
For $0\le k<m$ define $\rho_k(F)$ to be the infimum of
$\|\Delta F\|_{\mathrm{F}}$ such that $F+\Delta F$ fails uniform
affine recovery after deleting some $k$ rows. The perturbation norm
is the ordinary Frobenius norm on all coefficients including the offsets.
By Theorem~\ref{ph:eq} the same quantity applies to phase and magnitude.
To cover $E$ substitutions and $S$ erasures set $k=2E+S$.
For a real list $a$ put $|a|_{(k)}=\min_{|J|=m-k}\|a_J\|_2$.
Define
\[
  D(x,y)=\min_{|\zeta|=1}\|\widehat{x}-\zeta\widehat{y}\|_2 .
\]
This is positive for distinct affine inputs. It is the quotient
distance after adjoining the anchor, and can be much smaller than
$\|x-y\|_2$.

Let $H=\C^d\times\R$ be a real Euclidean subspace of
$\C^{d+1}$. For a real two-plane $V\subseteq H$ define
\[
  s_j(V)=\min_{u\in V,\ \|u\|=1}|F_j u|.
\]
It is the smaller singular value of the real two-by-two matrix of
the restricted row, using orthonormal bases of $V$ and $\C$.

\begin{theorem}[Three forms of the same margin]\label{ph:radius}
For $d\ge 1$ one has
\begin{equation}\label{ph:marginEq}
 \rho_k(F)
   =\min_{\substack{V\subset H\\\dim_{\R} V=2}}
          |(s_j(V))_j|_{(k)}
   =\inf_{x\ne y}
          \frac{|M_f(x)-M_f(y)|_{(k)}}{D(x,y)} .
\end{equation}
The last infimum is unchanged when restricted to pairs with
$\widehat{x}^*\widehat{y}=0$. A zero margin is possible for an
injective array.
\end{theorem}
\begin{proof}
Fix the retained indices $J$. An affine failure on $J$ means, by
\eqref{ph:rank}, that on some plane $V$ spanned over the reals by
$(x,1)$ and $(u,0)$ with $u\ne 0$, all the restricted rows in $J$
have rank at most one. These are precisely the planes not contained
in $\C^d\times\{0\}$. For a given plane the least change to row $j$
to make its real restriction singular has norm $s_j(V)$:
the changed row must vanish at some unit vector $w\in V$, and a
minimizing $w$ attains the bound by subtracting $(F_j w)w^*$, a
complex-linear row of norm $|F_j w|$.
The rows are independent in the perturbation cost.
The indicated planes are dense among all real two-planes in $H$,
by adding a small real last coordinate to one basis vector if necessary.
Continuity and compactness give the first equality, including a possible
infimum at infinity. Deleting rows takes the finite minimum over $J$.

For arbitrary distinct inputs choose a unit complex number $\zeta_j$
at each row aligning its two values. Thus
\[
  |F_j(\widehat{x}-\zeta_j\widehat{y})|
  =\big||F_j\widehat{x}|-|F_j\widehat{y}|\big|.
\]
A row change making this expression zero costs at most the right
side divided by $D(x,y)$. The changed rows have a magnitude collision,
so $\rho_k(F)$ is at most the last expression in \eqref{ph:marginEq}.

For the reverse inequality take a plane with a nonzero last coordinate,
and choose a real orthonormal basis $u,v$ with $u$ having last
coordinate $c>0$ and $v$ having last coordinate zero. Put
$\widehat{x}=(u+iv)/c$ and $\widehat{y}=(u-iv)/c$.
Their complex inner product $\widehat{x}^*\widehat{y}$ vanishes because
$\|u\|_2=\|v\|_2=1$ and $\operatorname{Re}(u^*v)=0$, while
$\|\widehat{x}\|_2^2+\|\widehat{y}\|_2^2=2(\|u\|_2^2+\|v\|_2^2)/c^2=4/c^2$;
hence $D(x,y)=2/c$.
For a row with values $a=F_j u$, $b=F_j v$, the two numbers
$|a+ib|,|a-ib|$ are the sum and difference, in some order, of the
two real singular values, since their squares have the same middle
term $|a|^2+|b|^2$ and differ from it by twice the signed determinant.
The amplitude discrepancy divided by $D(x,y)$ is therefore $s_j(V)$.
Taking planes approaching a minimizer proves the last equality and
the orthogonal-pair assertion.
\end{proof}

The homogeneous reduction to orthogonal pairs is already known
\cite[Theorems~1.1 and~2.1]{AAFG}; see also the perturbation estimates
of \cite{AFGLS}. Here the affine chart and the fixed anchor restrict
the planes. The ratio in \eqref{ph:marginEq} uses magnitude data,
even when its value describes distance to loss of phase injectivity;
it need not describe sensitivity to additive errors in the measured angles.

\begin{corollary}[The cost of a positive margin]\label{ph:interior}
For each retained mask $J$, positive margin is equivalent to uniform
homogeneous magnitude recovery by the augmented rows
\[
  \begin{bmatrix}A_J& b_J\\0&1\end{bmatrix}.
\]
With no erasures the smallest count for positive affine margin is
$m_{\mathrm{PR}}(d+1)-1$. For $k$ deletions the count lies between
$m_{\mathrm{PR}}(d+1)-1+k$ and $4d-1+k$. When $d$ is a power of two,
including $1$, it is exactly $4d-1+k$.
\end{corollary}
\begin{proof}
A plane at infinity with singular restrictions on every retained row
is equivalent to a failure of homogeneous magnitude recovery by $A_J$:
the orthogonal construction $u\pm iv$ gives a nontrivial collision
including the case of a common kernel, while conversely a kernel
supplies such a plane and independent inputs of equal magnitudes
supply one by the calculation in Theorem~\ref{ph:eq}.
Thus we need both affine recovery and homogeneous recovery at infinity.
The final anchor row allows normalization when the last coordinate is
nonzero and leaves exactly the homogeneous problem when it is zero.

Any smallest homogeneous recovering array in dimension $d+1$ has
a nonzero row. An invertible change of variables makes it the anchor
without affecting recovery, proving the unpunctured count.
Deletion gives the lower bound. At $4d$ homogeneous rows a generic
array succeeds by \cite[Theorem~1.1]{CEHV}. Choose $4d+k$ generic
rows so every $4d$-subset succeeds, then fix one as the anchor.
For $d$ a power of two use \cite[Proposition~5.4]{CEHV}.
\end{proof}

\paragraph{A sharp contrast in design requirements.}
The real polynomial evaluation rows in Theorem~\ref{ph:array} have
zero global calibration margin for every $d\ge 2$, regardless of the
number of nodes. Their linear parts have a conjugation ambiguity,
for instance on $(1,i,0,\ldots)$ and its conjugate in the real basis.
One can see the approaching failure directly: for any independent
$u,v$ with $|Au|=|Av|$, choose a complex functional $\ell$ with
$\ell u=\ell v=1$, and for $\varepsilon>0$ replace $A$ by
$A-\varepsilon b\ell$. The signals $u/\varepsilon,v/\varepsilon$ then
have identical magnitudes, so the perturbed apparatus fails both uniform
tests. The signals witnessing this loss escape every fixed ball, so the
bounded estimate in Theorem~\ref{ph:condition} is consistent with this
fact. Non-openness of the set of recovering affine arrays was already
proved in \cite[Theorem~3.3]{Gao}.

\section{The exact cost of errors under feedback}\label{ph:adaptiveerr}
\begin{theorem}[Errors add the same cost]\label{ph:adaptnoise}
In each of the four problems of Theorem~\ref{ph:feedback}, allow
sequential feedback, up to $E$ arbitrary substitutions, and up to
$S$ erasures announced at the time of the reply. The minimum
worst-case number of queries is the clean adaptive number $n$
plus $2E+S$.
\end{theorem}

\begin{proof}[A common lower bound]
After erasing the first $S$ queries, run any strategy for $n-1$
clean replies. There is some branch leaving two inequivalent
inputs possible by the clean lower bound. Pad early stopping by
irrelevant questions if necessary. On the last at most $2E$ questions
answer as the first input for the first at most $E$ of them and as
the second for the remainder. Each input is compatible with the
observed branch after at most $E$ substitutions. Changing future
queries in response to the branch cannot remove this ambiguity.
\end{proof}

\paragraph{The strategy for all upper bounds.}
Repeat a query on an announced erasure and ignore the erased position.
At the other positions maintain the following invariant: along a
single reported history, \emph{every} subset of $n$ positions has
at most one input class agreeing with all its reports. It suffices
to impose the invariant as each new position arrives. After $n+2E$
positions two competing inputs would agree with the reports on
at least $n$ common positions, which proves uniqueness. The strategy
can enumerate subsets when decoding; no computation-time bound or
two-batch claim is made for this version with substitutions.
A malformed symbol can be replaced by a fixed legal one on receipt.

\begin{proof}[Phase measurements]
Consider every subset of previous reports. In the affine problem,
the inputs agreeing on that subset form an intersection of a real
affine space with strict linear inequalities, since a nonzero phase
specifies an oriented ray and a zero specifies two real equalities.
For every nonempty such set of positive dimension choose the next
affine form so that the phase is nonconstant and every phase fiber
has strictly smaller dimension. To do so, take two distinct points
in the set and require their new values to have nonzero real area.
For that particular pair the area is a nontrivial polynomial in
the parameters of the row, since an affine row can assign the two
values $1,i$. Thus all finitely many requirements can be imposed
at once. A nonzero report then requires at least one nontrivial
real equality on the affine hull, and zero does as well.
Starting at dimension $2d$, any $2d$ selected reports leave at most
a point, even if intermediate reports were wrong.

In the homogeneous case use real linear hulls of the corresponding
cones. In dimension at least two pick two real-linearly independent
points in the cone. A complex-linear functional with nonzero area on
them exists: if they are complex independent, prescribe $1,i$,
and if they are dependent the proportionality constant is nonreal.
Apply the same finite avoidance at each step. After $2d-1$ chosen
replies the hull has dimension at most one. If some report is nonzero,
only a single positive ray can remain. If all are zero, the solution
space is complex linear and must be zero. This also works for $d=1$.
\end{proof}

\begin{proof}[Magnitude measurements]
We give finite-list arguments that do not rely on regular values.
Keep every $d$ linear rows independent. In the affine case also
keep every $d+1$ augmented rows $(a_j,b_j)$ independent. At intermediate
stages require independence for every smaller subfamily as well.
A new row can meet these conditions by avoiding finitely many proper
linear subspaces. At the same time ask its squared magnitude to
distinguish the elements within each already finite list arising
from $n-1$ earlier reports. Each required distinction excludes a
proper polynomial zero set. We show that all those lists are finite.

For affine magnitudes take any $2d$ rows with fixed squared readings.
Put $l_j(x)=a_j x+b_j$. On the resulting fiber, the product of
any $d+1$ distinct $l_j$ equals a polynomial in $x$ of degree at
most $d$: a linear combination of their conjugate affine forms equals
the constant one, so multiplying this relation by the product and
replacing $l_j\overline{l_j}$ by its prescribed value lowers the degree.
The leading parts of the products span all homogeneous polynomials of
degree $d+1$ in $x$: write each factor in a monomial as a combination
of unused linear rows in succession, noting that at every step at least
$d$ rows remain. Hence all polynomial functions of $x$ on this fiber
reduce to degree at most $d$. This finite-dimensional space separates
arbitrary finite subsets by polynomial interpolation, so the fiber
is finite. A further distinguishing row proves the invariant for
$n=2d+1$.

For homogeneous magnitudes in $d\ge 2$ take any $2d-1$ rows.
On the fiber consider polynomials in the entries of $xx^*$.
Every homogeneous term of bidegree $(d,d)$ in $x,\overline{x}$
is a linear combination of products of $d$ distinct $a_j x$
times a degree-$d$ monomial in $\overline{x}$, by the same unused-row
argument. In each term express one conjugate factor using the
conjugates of those $d$ independent rows. A known squared magnitude
now lowers both degrees by one. Iterating proves finite dimension
for the polynomial functions on the set of candidate matrices
$xx^*$. This set is finite and indexes the desired orbits, including
zero. One further distinguishing row gives $n=2d$. When $d=1$
one simply repeats a nonzero row.
\end{proof}

The same method works after any partial history, with choices based
only on earlier reports. A phase orientation cannot in general be
discarded in the homogeneous adaptive problem, since a negative
multiple would then have identical unoriented lines.

\section{A common identity over quadratic extensions}\label{ph:quadratic}
Let $E/K$ be a separable quadratic field extension with involution
$z\mapsto\bar{z}$ and norm $N(z)=z\bar{z}$. Use a finite family of
$E$-affine forms $f_j(x)=a_j x+b_j$ on $E^d$. Compare $N(f_j(x))$
with the projective reading $K f_j(x)$, keeping the zero space as a
distinct symbol. The latter observation is a direction in a
two-dimensional $K$-vector space. We consider exact recovery in the
affine model, and allow repeated rows.

For $x\in E^d$ and $0\ne v\in E^d$, let $D(x,v)$ be the number of
rows where $f_j(x)$ and $a_j v$ are independent over $K$. Let $n_t(x,v)$
count rows with $a_j v\ne 0$ and $f_j(x+tv)=0$, $t\in K$.
Write $d_N,d_P$ for the respective minimum Hamming distances over
distinct inputs, including zero for a noninjective system.

\begin{theorem}[The exact cost of zero symbols]\label{ph:zero}
In every characteristic,
\begin{align*}
 d_N&=\min_{x,v\ne 0}D(x,v),\\
 d_P&=\min_{x,v\ne 0}\left(D(x,v)+\min_{s\ne t\in K}
                                  (n_s(x,v)+n_t(x,v))\right).
\end{align*}
Here and below only $v$ is required to be nonzero. In particular the
distances agree if $K$ is infinite. For $|K|=q$ and $m$ rows, write
$m-d_N=kq+r$, $0\le r<q$. Then
\[
  d_N\le d_P\le d_N+2k+\mathbf{1}_{r=q-1}.
\]
For every $q\ge 3$ and every $m$ the upper correction is attained
by an example with $d_N=0$ in dimension one.
\end{theorem}
\begin{proof}
Choose $\lambda\in E\setminus K$. Direct expansion gives
\[
  N(z+\lambda w)-N(z+\bar{\lambda}w)
  =(\lambda-\bar{\lambda})(\bar{z}w-z\bar{w}).
\]
This vanishes exactly for a dependent pair. The map
$(x,v)\mapsto(x+\lambda v,x+\bar{\lambda}v)$ is invertible and
$v\ne 0$ corresponds to distinct inputs. This proves the first formula,
without division by two. For $s,t\in K$ distinct, two projective
readings on $x+sv,x+tv$ always differ on independent rows.
On a dependent row they differ just when one of the two values is
zero and the other is not. These are exactly the indicated root
counts. Every pair of distinct inputs occurs on a line of this form.

Take a pair minimizing $D$. The sum of the root multiplicities
is at most $m-d_N$. The smallest two multiplicities have sum at
most $2k+\mathbf{1}_{r=q-1}$: if the smallest is $u\le k$,
the bound $u+\lfloor(m-d_N-u)/(q-1)\rfloor$ is nondecreasing in
$u$, so substitute $k$.
For sharpness repeat the rows $z-t$, $t\in K$, with multiplicities
as equal as possible. Conjugate inputs have the same norms.
Two different points of $K$ differ in projective symbols just at their
two centers. For any other pair there is at most one center at which
the two directions coincide, since the line through the pair is not
the base line $K$. The other $q-1$ centers include at least two
when $q\ge 3$. This proves the claim.
\end{proof}

\begin{corollary}\label{ph:quad-count}
The minimum for uniform affine norm recovery over any such extension
is exactly $3d$. The projective minimum is also $3d$ for infinite $K$
or for $q\ge 2d+2$.
\end{corollary}
\begin{proof}
If the linear rows fail to span, a kernel vector is invisible.
Otherwise take $x$ making $d$ independent rows zero. To impose
$D(x,v)=0$ requires at most $m-d$ homogeneous $K$-linear equations
in $2d$ variables, one per remaining row. Thus $m<3d$ gives
$d_N=0$. At most $m-d+1$ different roots can occur on this line,
since the selected $d$ rows can have only the root zero. Under the
stated size condition there are two unoccupied parameters, so $d_P=0$
as well. Conversely use the three norm readings at
$z,z+1,z+\lambda$ for every coordinate. Taking differences determines
the two trace pairings with $1$ and $\lambda$, which determine $z$ by
separability. Alternatively, the three noncollinear centers give
projective recovery directly.
\end{proof}

\section{Verification scope and provenance}
The ancillary directory \texttt{anc/} in the source package contains
seven Lean~4 modules built under Lean~4.37.1 with Mathlib at tag
\texttt{v4.37.1}, together with the verification script
\texttt{anc/check.py} and \texttt{anc/lean-toolchain}.
Specifically, the four modules \texttt{PhaseScalar.lean},
\texttt{PhaseAffine.lean}, \texttt{PhaseHomogeneous.lean}, and
\texttt{PhaseCount.lean} formally verify Theorem~\ref{ph:eq} under
arbitrary masks, the angular rank criteria, and Theorem~\ref{ph:count}
independently of the magnitude literature (with the normalized complex
symbol defined by literal division by the norm, sending zero to zero).
The module \texttt{Quadratic.lean} checks the exact pair identities
behind Theorem~\ref{ph:zero} under explicit involution assumptions, and
\texttt{Curve.lean} (importing \texttt{Moments.lean}) verifies the
polynomial uniqueness statements of Theorem~\ref{ph:array} from any
sufficient set of agreeing nodes. All seven modules compile with
warnings treated as errors (\texttt{-DwarningAsError=true}) and depend
only on the standard Lean axioms \texttt{propext},
\texttt{Classical.choice}, and \texttt{Quot.sound}.
The external dimension bounds, adaptive arguments, calibration margin
identities, error counts, linear-system decoders, and Chebyshev
stability estimates have written proofs outside this formalization.
The accompanying exact arithmetic test scripts \texttt{anc/phase.py},
\texttt{anc/curve.py}, and \texttt{anc/quadratic.py} (with helper
\texttt{anc/local.py}) exercise the Gaussian-integer collision
construction, exact polynomial decoders, and finite-field quadratic
extensions.

This manuscript and its accompanying Lean formalizations and verification
scripts were developed with substantial AI assistance; all formal modules
were compiled and axiom-checked locally, and the mathematical arguments
and numerical constants were independently audited prior to submission.

\end{document}